\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The Saks-Wigderson Exponent for Read-Once Threshold Formulas}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\Thr}{\mathrm{Thr}}
\newcommand{\OR}{\mathrm{OR}}
\newcommand{\AND}{\mathrm{AND}}
\newcommand{\cC}{\mathcal C}
\newcommand{\Rb}{\overline R}
\newcommand{\dist}{\operatorname{dist}}

\title{The Saks--Wigderson Exponent for Read-Once Threshold Formulas}
\author{Sebastian Ben Daniel\\[2pt]
\small Ben-Gurion University of the Negev\\
\small\texttt{sebastia@post.bgu.ac.il}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
How much can randomness save when a Boolean function is evaluated by
reading its input bits one at a time? For the game tree, the complete
binary AND--OR tree on $n$ leaves, every deterministic algorithm reads all
$n$ bits on some input, while the best randomized algorithm reads about
$n^{\alpha}$ of them, where $\alpha=\log_2\frac{1+\sqrt{33}}4=0.7537\ldots$
(Snir; Saks and Wigderson). Saks and Wigderson conjectured in 1986 that no
Boolean function allows a larger saving. Pointer functions refuted this for
general functions in 2015, but for read-once AND--OR formulas, the class
in which the conjecture was born, it stayed open. The best proved bounds
there are $\Omega(n^{0.51})$ (Heiman and Wigderson, 1991) and Kothari's
recent $\Omega(n^{0.5148})$ for all evasive functions; a computer-assisted
argument of Amano gives the exponent $0.99\alpha$ assuming a statement that
he checked only approximately.

We prove the conjecture for read-once formulas. Every read-once formula on
$n$ variables whose gates are AND, OR, NOT, nonconstant symmetric gates or
weighted threshold gates that depend on all of their inputs needs at least
$(1-2\eps)\,n^{\alpha}$ queries in expectation to be computed with error
$\eps$. The exponent is best possible, and the bound also holds when
different bits have different query costs.

Saks and Wigderson's own lower bound records two numbers for each
subformula, the cost of finding a hidden bit when the subformula evaluates
to $0$ and when it evaluates to $1$. Heiman and Wigderson showed that it
falls below $n^{1/2+\delta}$ on some unbalanced formulas. We change one
step of the construction: at a gate whose two inputs have very different
costs, the hidden bit is placed in the cheaper input less often. We then
show, by elementary inequalities and with no computer, that the potential
$\sqrt{4ab-a^2-b^2}$ of the two numbers never falls behind the game tree.
We also determine which monotone gates with at most four inputs satisfy the
bound, prove the local inequality for any gate with one dominant input,
and show by a five-input example where the reduction to binary gates stops.
\end{abstract}

\section{Introduction}\label{sec:intro}

\paragraph{The question.}
In the decision tree model an algorithm computes a Boolean function
$f(x_1,\ldots,x_n)$ by reading input bits one at a time, choosing each
bit based on the bits read so far, and it pays one unit per bit read.
Let $D(f)$ be the number of bits that the best deterministic algorithm
reads on its worst input. A randomized algorithm may flip coins; let
$R_\eps(f)$ be the number of bits that the best randomized algorithm
reads on its worst input when it must be correct with probability at
least $1-\eps$ on every input, and $R(f)=R_{1/3}(f)$. Most functions
need almost all their bits either way. The question is how large the
gap between $D(f)$ and $R(f)$ can be, and what kind of function makes
randomness useful.

\paragraph{Game trees.}
The classical example is the evaluation of a game tree. In a two-player
game in which each player has two moves per turn, the value of the
starting position after $d$ turns is computed by a complete binary tree
of depth $d$ whose levels alternate between OR gates (the player to move
wins if some move wins) and AND gates (the player wins if every reply of
the opponent still wins), applied to the $n=2^d$ final positions. An
adversary that answers every query so that the queried bit never decides
its gate forces every deterministic algorithm to read all $n$ bits. Snir
\cite{snir} observed that randomness helps: evaluate a random child
first and skip the other child when the first one already decides the
gate. Saks and Wigderson \cite{sw} showed that this algorithm is optimal
among zero-error algorithms and that it reads $\Theta(n^\alpha)$ bits on
its worst input, where
\[
 \lambda=\frac{1+\sqrt{33}}4,\qquad \alpha=\log_2\lambda=0.753724\ldots;
\]
Santha \cite{santha} extended the lower bound to bounded error. It is a randomized form of the pruning used in game-tree search.

\paragraph{The conjecture.}
Saks and Wigderson conjectured that this example is extremal: every
Boolean function has zero-error randomized complexity
$\Omega(D(f)^\alpha)$. The general lower bound is
$\Omega(D(f)^{1/2})$ for zero error \cite{bi,tardos,hh}. Almost thirty
years later Ambainis, Balodis, Belovs, Lee, Santha and Smotrovs
\cite{abblss} and Mukhopadhyay and Sanyal \cite{ms} refuted the
conjecture with variants of the pointer function of G\"o\"os, Pitassi and
Watson; the first of these reaches the quadratic gap. These functions are
built so that a few random probes can follow a chain of pointers to a
certificate. They have nothing in common with game trees.

The conjecture remained open for \emph{read-once AND--OR formulas}, the
class where it was born: formulas over AND, OR and NOT in which each
variable occurs exactly once. (Over arbitrary gates it fails, even with
bounded fan-in; see Section~\ref{sec:open}.)
They include all game trees, balanced or not. Every read-once AND--OR
formula has $D(f)=n$, so for this class the question is simply how few bits a
randomized algorithm can read. For all read-once AND--OR formulas
Heiman and Wigderson \cite{hw} proved $\Omega(n^{0.51})$ for zero error
in 1991. Very recently Kothari \cite{kothari} proved
$R(f)=\Omega(n^{0.5148})$ for every evasive function, that is, every $f$
with $D(f)=n$; this applies to read-once AND--OR formulas and is the best
bound proved so far. Heiman, Newman and Wigderson
\cite{hnw} proved $\Omega(n/2^d)$ for read-once threshold formulas of
depth $d$, which is strong only for shallow formulas. Amano \cite{amano}
reduced the conjecture for read-once formulas to an inequality about a
real function, which he did not prove. He checked the inequality
approximately by computer and showed that it would give the exponent
$0.99\alpha$; this is a conditional, computer-assisted bound. Leonardos \cite{leonardos} gave lower bounds for uniform
read-once threshold formulas, and Magniez et al.\ \cite{mnsstx} for
recursive majority, a read-once formula of majority gates whose exact
complexity is still unknown.

\paragraph{Why this class matters.}
Read-once formulas are the simplest functions built by composition, and
composition is where randomized query complexity is hardest to control:
a lower bound that loses a constant factor at each gate loses a power of
$n$ on a formula of logarithmic depth. For the other models the answer
on read-once formulas has long been known. Deterministically every
read-once AND--OR formula is evasive. For quantum algorithms Barnum and Saks
\cite{bs} proved $\Omega(\sqrt n)$ for every read-once formula, and
Ambainis, Childs, Reichardt, \v{S}palek and Zhang \cite{acrsz} gave
$n^{1/2+o(1)}$ for every AND--OR formula. The classical randomized model
was the one left open. Lower bounds on randomized query complexity also
transfer to communication complexity through lifting theorems
\cite{gpw}, so the bound below applies to read-once formulas composed
with a suitable gadget.

\paragraph{The result.}
A \emph{read-once threshold formula} is a rooted tree whose leaves are
distinct variables and whose internal nodes are gates. We allow NOT,
any nonconstant symmetric gate, in particular the threshold gates
$\Thr^m_t(y)=[|y|\ge t]$ for $1\le t\le m$, which include AND and OR of
any fan-in, and any weighted threshold gate
$y\mapsto[w_1y_1+\cdots+w_my_m\ge\theta]$ with real weights of either
sign that depends on all of its inputs. More generally we allow the
monotone \emph{shifted} gates of Section~\ref{sec:proof}. Let $c_i>0$ be the cost of reading $x_i$, and let
$\Rb_{\eps,c}(f)$ be the least, over randomized algorithms that err with
probability at most $\eps$ on every input, of the largest expected cost
over inputs. With unit costs, $R_\eps(f)\ge\Rb_{\eps,1}(f)$.

\begin{theorem}\label{thm:main}
Let $p=1/\alpha$. For every read-once threshold formula $F$ and every
$0\le\eps<1/2$,
\[
 \Rb_{\eps,c}(F)\ \ge\ (1-2\eps)\Bigl(\sum_i c_i^{p}\Bigr)^{1/p}.
\]
In particular $R_\eps(F)\ge(1-2\eps)\,n^{\alpha}$ and $R(F)\ge n^\alpha/3$.
For zero-error algorithms ($\eps=0$) the expected number of queries on
the worst input is at least $n^\alpha$, with no constant lost.
\end{theorem}

\begin{corollary}\label{cor:sw}
Every read-once threshold formula $F$ has $R(F)=\Omega(D(F)^\alpha)$.
\end{corollary}
\begin{proof}
Always $D(F)\le n$, so Theorem~\ref{thm:main} gives
$R(F)\ge n^\alpha/3\ge D(F)^\alpha/3$.
\end{proof}
For read-once AND--OR formulas, and over symmetric gates, $D(F)=n$, since
an adversary that answers each gate evasively forces every deterministic
algorithm to read all variables.

The exponent is best possible, already for monotone formulas, because of
the game tree. The gates need not be monotone: parity gates and
exact-weight gates are symmetric and are covered. The proof uses no
computer. Every numerical step is an exact bound on an explicit rational
expression that can be checked by hand, and the same holds for
Corollary~\ref{cor:small} below, whose finite case analysis is a table
in Section~\ref{sec:small}. Corollary~\ref{cor:sw} is stronger than the conjecture as stated,
since it allows bounded error. With costs, the bound is the
$\ell_{1/\alpha}$ norm of the cost vector. This weighted form is what
makes the induction work: a subformula enters its parent gate like a
single bit whose cost is its own lower bound.

\paragraph{The method of Saks and Wigderson, and what is new.}
Saks and Wigderson proved their lower bound for the game tree by tracking,
for every subformula $G$, two numbers $R_0(G)$ and $R_1(G)$: how much an
algorithm must pay on inputs where $G$ evaluates to $0$ and where it
evaluates to $1$. They gave a recursion for these numbers at AND and OR
gates and proved that it is a lower bound for every read-once AND--OR
formula with binary gates (see \cite[Theorem~2.2]{hw}). On the game tree it
gives $\Theta(n^\alpha)$. Tracking two numbers is essential: Heiman and
Wigderson note that a recursion with one number per subformula cannot
give an exponent above $0.58$ on the game tree \cite[Remark~2.8]{hw}.

The recursion fails on unbalanced formulas. Heiman and Wigderson
\cite[Theorem~6.4]{hw} built formulas, in which each OR gate joins a single
variable to a large subformula, on which it is $o(n^{1/2+\delta})$ for
every $\delta>0$, although their true complexity is linear. This is why
they had to combine it with restriction arguments, which give only the
exponent $0.51$. The table shows the effect on their family with unit
costs.
\begin{center}\small
\begin{tabular}{rrrr}
\toprule
$n$ & $\max\{R_0,R_1\}$ (Saks--Wigderson) & $n^\alpha$ & $\Phi/\sqrt2$ (this paper)\\
\midrule
42 & 19.5 & 16.7 & 19.1\\
184 & 53.6 & 50.9 & 62.4\\
758 & 132.6 & 148.1 & 205.8\\
6131 & 475.8 & 715.7 & 1418.3\\
\bottomrule
\end{tabular}
\end{center}
The last column uses the potential $\Phi$ introduced below; the proof of
Theorem~\ref{thm:main} shows that it is always at least $n^\alpha$.

Our proof follows the same plan, and Section~\ref{sec:binary} shows that
the Saks--Wigderson recursion is one case of it: the case in which the
hidden bit of an OR gate is placed in each input with probability
proportional to that input's cost. When one input is much more expensive
than the other on its one side, we place the hidden bit in the cheap input
less often than that (Section~\ref{sec:unequal}). This one change keeps the
recursion from collapsing on unbalanced formulas. The second ingredient is
a way to compare pairs of numbers: we show that the potential
$\Phi(a,b)=\sqrt{4ab-a^2-b^2}$ of the two costs, raised to the power
$1/\alpha$, is superadditive at every gate. The game tree is the case of
equality, so the inequality has no slack, and proving it for all pairs of
inputs is the technical core of the paper.

\paragraph{Gates of small fan-in.}
The method applies to any gate that agrees with a binary AND--OR tree on
the inputs the construction uses. For monotone gates with at most four
inputs this covers every gate of full degree (Section~\ref{sec:small})
and, by the shifted case, every gate that depends on all of its inputs
except the \emph{path gate} $P=x_1x_2\vee x_2x_3\vee x_3x_4$ and its
relabelings. For the path gate the bound in terms of the number of
leaves is false. Read $x_2$ or $x_3$, each with probability $\frac12$;
what remains is a two-input AND or OR, which we evaluate in random order.
This costs at most $\frac{11}4$ in expectation on every input and never
errs, while $4^\alpha>2.84$. Composing it with itself gives zero-error
cost at most $n^{\log_4(11/4)}<n^{0.73}$ on the $n=4^k$ leaves of the
iterated path. This does not contradict the conjecture, since $P$ has
degree $3$ and $D(P)=3$. For a monotone formula, a \emph{monomial} of $F$
is a set $S$ whose product $\prod_{i\in S}x_i$ has a nonzero coefficient
in the unique multilinear polynomial of $F$; the largest monomial has
size $\deg F$.

\begin{corollary}\label{cor:small}
Let $F$ be a read-once formula without negations whose gates are
monotone gates with at most four inputs or weighted threshold gates with
positive weights. Then
\[
 \Rb_{\eps,c}(F)\ \ge\ (1-2\eps)\max_{S}\Bigl(\sum_{i\in S}c_i^{p}\Bigr)^{1/p},
\]
over all monomials $S$ of $F$. If every gate depends on all of its inputs
and none is a path gate, the maximum can be replaced by the sum over all
variables, as in Theorem~\ref{thm:main}.
\end{corollary}

For general monotone functions the companion paper \cite{dh} proves
$R(f)=\Omega(\deg(f)^{2/3})$ by a different method, and whether the
exponent $\alpha$ holds there is open. Section~\ref{sec:small} shows that
the monotone gate on five bits that accepts an edge of the five-cycle
agrees with no binary AND--OR tree on the relevant inputs, although it
has full degree.

\paragraph{Organization.}
Section~\ref{sec:overview} explains the proof on examples.
Section~\ref{sec:hidden} defines the costs of a hidden bit and proves
that they compose. Section~\ref{sec:binary} states the inequality for one
binary gate and Section~\ref{sec:proof} derives Theorem~\ref{thm:main}
from it, including the reduction for weighted threshold gates. Sections~\ref{sec:power}--\ref{sec:unequal} prove the
inequality. Section~\ref{sec:small} treats gates of small fan-in and
Section~\ref{sec:dominant} proves the local inequality for gates with
one dominant input, and Section~\ref{sec:open} lists open problems. The appendix describes a
script that rechecks the finite computations.

\section{The proof on examples}\label{sec:overview}

\paragraph{Hiding one bit.}
A lower bound for randomized algorithms needs inputs on which every
algorithm does badly. We use two inputs at once. Before the algorithm
runs, we choose a random pair of inputs $(X^0,X^1)$ with $F(X^0)=0$ and
$F(X^1)=1$. The two inputs agree except at a few positions. An algorithm
that answers correctly on both must at some point read a position where
they differ; until then it sees exactly the same bits on both inputs and
behaves identically. Let $h$ be the probability that it reads such a
position, and call this \emph{finding the hidden bit}. A correct
algorithm has $h\ge1-2\eps$. We will show that its expected cost on
$X^0$ is at least $A\cdot h$ and on $X^1$ at least $B\cdot h$, for
numbers $A,B$ that depend only on the formula. Then some input costs at
least $(1-2\eps)\max\{A,B\}$.

The algorithm sees the actual bit values and is not told when it has
found the hidden bit, so it keeps paying for whatever it reads
afterwards. This matters, because the cost after the hidden bit is found
differs on the two sides.

\paragraph{One OR gate.}
Let $F=x_1\vee x_2$. Take $X^0=00$, and let $X^1$ be $10$ or $01$ with
probability $\frac12$ each. An algorithm that reads one bit and stops
finds the hidden bit with probability $\frac12$ and pays $1$ on each
input. One that reads both bits on $00$ finds it for sure; it pays $2$ on
$X^0$, and on $X^1$ it pays $1$ or $2$ with probability $\frac12$ each,
since it may stop when it sees a one. So the zero side costs $2$ per
unit of $h$ and the one side costs $\frac32$:
\[
 (A,B)=(2,\tfrac32).
\]
If the two inputs of the OR are themselves subformulas whose hidden bits
cost $(a,b)$ each, meaning $a$ on the zero side and $b$ on the one side,
the same reasoning gives $(2a,\ b+a/2)$. For AND the roles of the two
sides are exchanged: $(a+b/2,\ 2b)$. These are the Saks--Wigderson rules
for equal inputs.

\paragraph{Why two numbers.}
On the game tree the levels alternate, so the pair evolves by
\[
 (a,b)\ \xrightarrow{\ \OR\ }\ (2a,\ b+\tfrac a2)\ \xrightarrow{\ \AND\ }\
 (2a+\tfrac b2+\tfrac a4,\ 2b+a),
\]
starting from $(1,1)$ at the leaves. This linear map grows by a factor
$\lambda^2$ every two levels, where $\lambda=\frac{1+\sqrt{33}}4$, while
the number of leaves grows by $4$; so the cost is $n^{\log_4\lambda^2}=
n^\alpha$. If we kept only the smaller of the two numbers, an OR of two
subformulas of cost $c$ would only be worth $\min\{2c,\frac32c\}=\frac32c$,
which gives $n^{\log_2 1.5}=n^{0.585}$, the limit noted by Heiman and
Wigderson for one-number recursions. The game tree is cheap for
randomized algorithms precisely because its two sides cost different
amounts, and the lower bound has to track both.

\paragraph{Unbalanced formulas.}
In a general formula the two inputs of a gate can have very different
costs. Hiding the one of an OR in each input with probability $\frac12$
is then wasteful: an algorithm reads the cheap input first and often
stops there. The Saks--Wigderson recursion corresponds to hiding it with probability
proportional to the cost of each input, which is right for inputs of comparable cost but
not when one input is far more expensive on its one side; then an
algorithm that reads only the cheap input pays little per unit of $h$. So we hide the one in the first input with a probability
$\rho$ that depends on the costs, and compute the resulting pair $(A,B)$
exactly (Section~\ref{sec:binary}). To compare pairs we need a single
number that grows correctly. We use
\[
 \Phi(a,b)=\sqrt{4ab-a^2-b^2},
\]
defined for $a/2\le b\le2a$, and prove that every binary gate satisfies
\[
 \Phi(A,B)^p\ \ge\ \Phi(a,b)^p+\Phi(c,d)^p,\qquad p=1/\alpha,
\]
where $(a,b)$ and $(c,d)$ are the pairs of its two inputs
(Lemma~\ref{lem:binary}). A bit of cost $c$ has $\Phi=\sqrt2\,c$, so by
induction the root has $\Phi\ge\sqrt2\,(\sum_ic_i^p)^{1/p}$, and
$\max\{A,B\}\ge\Phi/\sqrt2$ gives Theorem~\ref{thm:main}. On the game
tree the two costs approach the ratio $b/a=2/\lambda$, where the
inequality is an equality, so there is no slack to spare: any constant
loss at unbalanced gates would show up in the exponent.

\paragraph{Where the potential comes from.}
Let $M(a,b)=(2a,\ b+a/2)$ be the rule for an OR with two equal inputs.
The direction $v=(1,2/\lambda)$ satisfies $Mv=\lambda\,(2/\lambda,1)$:
the OR multiplies it by $\lambda$ and exchanges its coordinates, and the
AND at the next level exchanges them back. The potential must be
symmetric in $(a,b)$, because AND and OR exchange the two sides. Every
symmetric form $Q_\kappa(a,b)=\kappa ab-a^2-b^2$ therefore satisfies
$Q_\kappa(Mv)=\lambda^2Q_\kappa(v)$. For the potential to grow by at
least $\lambda^2$ near this direction, the difference
$Q_\kappa(M(a,b))-\lambda^2Q_\kappa(a,b)$ must vanish to second order at
$v$, and this singles out $\kappa=4$; then the difference is
$(\lambda^2-1)(b-2a/\lambda)^2\ge0$.

\paragraph{The hard part.}
Proving the inequality for all pairs of inputs is the
technical part of the paper (Sections~\ref{sec:power}--\ref{sec:unequal});
it reduces to one inequality in two variables and to bounds on explicit
rational expressions.

\paragraph{Threshold gates.}
A threshold gate $\Thr^m_t$ needs no new inequality. Take any binary tree
with $m$ leaves in which $t-1$ internal nodes are AND gates and the rest
are OR gates. On the inputs that our construction produces, every OR
gate has at most one true input and every AND gate at least one, and one
checks that the two sides then have exactly $t-1$ and $t$ ones. On such
inputs the binary tree agrees with $\Thr^m_t$, and the lower bound only
looks at these inputs (Lemma~\ref{lem:layers}). For a weighted threshold
gate we sort the inputs by weight and use a chain of AND and OR gates
whose pattern is read off from one input where the lightest variable is
pivotal (Lemma~\ref{lem:shifted}).

\section{The costs of a hidden bit}\label{sec:hidden}

Let $f$ be a nonconstant Boolean function on $n$ bits. A \emph{coupling}
for $f$ is a probability distribution $\mu$ on pairs $(x^0,x^1)$ with
$f(x^z)=z$. Each coordinate $i$ carries a pair of \emph{charges}
$(a_i,b_i)$ with $a_i,b_i>0$: reading $x_i$ costs $a_i$ if the bit read is
$0$ and $b_i$ if it is $1$. A \emph{stopping tree} is a deterministic
decision tree that may stop at any node and need not output anything; it
reads each coordinate at most once. For a stopping tree $T$ let
$\cost_T(x)$ be the total charge of the bits $T$ reads on input $x$, and
let $h_\mu(T)$ be the probability, for $(X^0,X^1)\sim\mu$, that $T$ reads a
coordinate where $X^0$ and $X^1$ differ. The runs of $T$ on $X^0$ and on
$X^1$ coincide until that moment, so $h_\mu(T)$ is determined by either
run.

\begin{definition}
A pair $(A,B)$ is \emph{guaranteed} by $\mu$ if every stopping tree $T$
satisfies
\begin{equation}\label{eq:guar}
 \E_\mu\cost_T(X^0)\ \ge\ A\,h_\mu(T),\qquad
 \E_\mu\cost_T(X^1)\ \ge\ B\,h_\mu(T).
\end{equation}
\end{definition}

The costs count the whole run on each input, including queries after the
pair has been distinguished. Averaging over shared coins,
\eqref{eq:guar} also holds for randomized trees, with $h_\mu$ including
the coins. If $(A,B)$ is guaranteed, so is every smaller pair. A single
variable with charges $(c,c)$ has the coupling $(0,1)$, which guarantees
$(c,c)$: a tree reads the bit or it does not.

\begin{lemma}\label{lem:err}
If $\mu$ guarantees $(A,B)$ under charges $(c_i,c_i)$, then
$\Rb_{\eps,c}(f)\ge(1-2\eps)\max\{A,B\}$.
\end{lemma}
\begin{proof}
Let $T$ be a randomized tree with error at most $\eps$ on every input. Run
it with the same coins on $X^0$ and $X^1$. With probability at least
$1-2\eps$ both runs are correct, so their outputs differ, so they read a
coordinate where the inputs differ. Thus $h_\mu(T)\ge1-2\eps$, and
$\max_x\E\cost_T(x)\ge\E_\mu\cost_T(X^z)$ for $z=0,1$.
\end{proof}
The lemma and its proof hold verbatim for answer-dependent charges
$(a_i,b_i)$, with $\Rb_{\eps,c}$ measured by those charges.

\begin{lemma}[Substitution]\label{lem:subst}
Let $f=g(f_1,\ldots,f_m)$ where $f_j$ is a nonconstant function on a block
$B_j$ of coordinates and the blocks are disjoint. Suppose that $\mu_j$ is
a coupling for $f_j$ guaranteeing $(a_j,b_j)$ under the charges of the
coordinates in $B_j$, and that $\nu$ is a coupling for $g$ guaranteeing
$(A,B)$ when logical input $j$ carries the charges $(a_j,b_j)$. Sample
$(Y^0,Y^1)\sim\nu$ and, independently, $(X^0_j,X^1_j)\sim\mu_j$ for each
$j$, and let the composite input on side $z$ be $X_j^{Y^z_j}$ in block $j$.
This is a coupling for $f$ that guarantees $(A,B)$.
\end{lemma}
\begin{proof}
It is a coupling since $f_j(X_j^{y})=y$ and $g(Y^z)=z$. Fix a stopping
tree $T$ on the composite coordinates. We simulate $T$ by a randomized
tree $S$ on a logical input $y\in\{0,1\}^m$. The tree $S$ samples all
block pairs $(X^0_j,X^1_j)$ in advance as private coins and runs $T$,
answering a query to a coordinate $k\in B_j$ by the common value of $X^0_j$
and $X^1_j$ at $k$ if they agree there. At the first query of $T$ to a
coordinate of $B_j$ where they differ, $S$ queries $y_j$, and from then on
it answers queries in $B_j$ from $X_j^{y_j}$. Each $y_j$ is queried at
most once. Before $y_j$ is queried, the answers in block $j$ do not depend
on it, so on input $y$ the tree $T$ sees exactly the composite input
$(X_j^{y_j})_j$.

Fix $y$, the coins of $S$ other than the pair $(X^0_j,X^1_j)$, and $j$.
The actions of $T$ in block $j$, with the replies in the other blocks
supplied by the fixed data, form a stopping tree $T_j$ on $B_j$, run on
$X_j^{y_j}$; it reads a differing coordinate of the pair exactly when $S$
queries $y_j$. By \eqref{eq:guar} for $\mu_j$, the expected cost of $T$
inside block $j$ is at least the charge of the answer $y_j$ times the
probability that $S$ queries $y_j$. Averaging over the fixed data and
summing over $j$, the expected cost of $T$ on the composite input built
from $y$ is at least the expected logical cost of $S$ on $y$, where a
query to $y_j$ costs $a_j$ or $b_j$ according to its answer. This holds
for each $y$ separately, whatever the interleaving of the blocks.

Now take $y=Y^z$. The runs of $T$ on the two composite inputs first differ
at a coordinate of a block $j$ with $Y^0_j\ne Y^1_j$ where $X^0_j$ and
$X^1_j$ differ, and this is exactly when $S$ queries a coordinate where
$Y^0$ and $Y^1$ differ. Hence the composite $h$ of $T$ equals $h_\nu(S)$,
and \eqref{eq:guar} for $\nu$, applied to the randomized tree $S$, gives
$\E\cost_T(X^z)\ge\E\,\mathrm{logical\ cost}_S(Y^z)\ge
A_z\,h_\nu(S)$ with $(A_0,A_1)=(A,B)$.
\end{proof}

\section{The binary inequality}\label{sec:binary}

Put
\[
 Q(a,b)=4ab-a^2-b^2,\qquad \Phi(a,b)=\sqrt{Q(a,b)},\qquad
 \cC=\{(a,b)\in(0,\infty)^2:\ a/2\le b\le 2a\}.
\]
On $\cC$, writing $b=ra$ with $\frac12\le r\le2$, we have
$Q=a^2(4r-1-r^2)\ge\frac34a^2>0$. Since $\partial_aQ=4b-2a\ge0$ and
$\partial_bQ=4a-2b\ge0$ on $\cC$, the potential is nondecreasing in each
argument there. It is symmetric, and $\Phi(a,b)\le\sqrt2\max\{a,b\}$: for
$b\ge a$, $Q-2b^2=b^2-(a-2b)^2\le0$ because $2b-a\ge b$.

\begin{lemma}\label{lem:binary}
Let $(a,b),(c,d)\in\cC$ be the charges of the two inputs of a binary OR.
There is a coupling for the OR that guarantees a pair $(A,B)\in\cC$ with
\begin{equation}\label{eq:binary}
 \Phi(A,B)^p\ \ge\ \Phi(a,b)^p+\Phi(c,d)^p .
\end{equation}
The same holds for a binary AND.
\end{lemma}

\paragraph{The coupling.}
For OR the zero input is $00$. The one input has a single one, in the
first position with probability $\rho$ and in the second otherwise. Let
$T$ be a stopping tree on two bits. On the zero input it reads the first
bit, the second, both, or neither, and $h$ is $\rho$, $1-\rho$, $1$ or $0$
accordingly. The ratio of cost to $h$ is $a/\rho$, $c/(1-\rho)$ or $a+c$,
and the last is a weighted average of the first two. Hence $\mu$ guarantees
on the zero side
\[
 A=\min\Bigl\{\frac a\rho,\ \frac c{1-\rho}\Bigr\}.
\]
On the one input we lower the cost by letting the tree stop as soon as it
sees a one. A tree that reads only the first bit has cost
$\rho b+(1-\rho)a$ and $h=\rho$; one that reads only the second has cost
$(1-\rho)d+\rho c$ and $h=1-\rho$; one that reads the first and then, on
seeing zero, the second has cost $\rho b+(1-\rho)(a+d)$ and $h=1$; and
symmetrically in the other order. So $\mu$ guarantees on the one side
\begin{equation}\label{eq:B}
 B=\min\Bigl\{b+\frac{1-\rho}\rho a,\ \ d+\frac\rho{1-\rho}c,\ \
 \rho b+(1-\rho)d+\min\{(1-\rho)a,\rho c\}\Bigr\}.
\end{equation}
The first two terms pay for a probe that misses. For AND, complement
inputs and output: the coupling has a single zero on the zero side and
$11$ on the one side, and both pairs of charges are swapped. Since $\cC$
and $\Phi$ are symmetric under swapping, the AND case follows from the OR
case.

\paragraph{Choosing the location.}
If $d-b\le c$ and $b-d\le a$, take $\rho=a/(a+c)$. Then
\begin{equation}\label{eq:prop}
 A=a+c,\qquad B=\frac{ab+cd+ac}{a+c}.
\end{equation}
The first two terms of \eqref{eq:B} are $b+c$ and $d+a$, and
$(b+c)(a+c)-(ab+cd+ac)=c(b+c-d)\ge0$, and similarly for $d+a$, so the
third term is the minimum. With $\rho=a/(a+c)$ for all inputs, $A$ and
$B$ are exactly the Saks--Wigderson recursion: $R_0$ adds over the inputs
of an OR, and $R_1$ is $\min\{b+c,\,a+d,\,(ab+cd+ac)/(a+c)\}$
\cite[Definition~2.1]{hw}. When $d-b>c$ the minimum is $b+c$, attained by
the tree that reads only the first input, and this is where the recursion
loses: it does not grow with $d$. We choose $\rho$ differently there. If $d-b>c$, use homogeneity to set $c=1$, let
$x>0$ be the positive root of
\begin{equation}\label{eq:x}
 x(x+d-b-a)=a,
\end{equation}
and take $\rho=x/(1+x)$. The quadratic $x^2+(d-b-a)x-a$ has one positive
root, and its value at $x=a$ is $a(d-b-1)>0$, since $d-b>c=1$; so $x<a$. Then $A=1+x$. The
first and third terms of \eqref{eq:B} are $b+a/x$ and
$(xb+d+x)/(1+x)$; multiplying the first by $1+x$ and subtracting the
numerator of the second gives $b+a/x+a-d-x$, which is zero by
\eqref{eq:x}. The second term,
$d+x$, exceeds $d+x-a$. Therefore
\begin{equation}\label{eq:uneq}
 A=1+x,\qquad B=b+\frac ax=d+x-a .
\end{equation}
If $b-d>a$, exchange the two children. Section~\ref{sec:prop} proves
\eqref{eq:binary} and $(A,B)\in\cC$ for \eqref{eq:prop}, and
Section~\ref{sec:unequal} for \eqref{eq:uneq}. This choice of $\rho$
suffices for the proof, but it does not always maximize the potential.
For inputs with charges $(\frac{99}{230},\frac{99}{115})$ and $(1,2)$ it
gives $\rho=\frac9{32}$, while $\rho=\frac27$ increases $Q(A,B)$ by
$\frac{683}{211600}$.

\paragraph{Equality at the alternating tree.}
For equal children $(a,b)=(c,d)$ we have $\rho=\frac12$ and
$(A,B)=(2a,b+a/2)$. At $b/a=2/\lambda$,
\[
 Q(2a,b+a/2)-\lambda^2Q(a,b)=(\lambda^2-1)(b-2a/\lambda)^2=0,
\]
and $2\Phi(a,b)^p=\lambda^p\Phi(a,b)^p=\Phi(A,B)^p$ since $\lambda^p=2$.
So \eqref{eq:binary} is an equality there, and the unequal-children case
must retain this equality while handling trees that probe only the cheaper
child.

\section{Proof of the theorem}\label{sec:proof}

\begin{lemma}\label{lem:layers}
Let $\mathcal B$ be a binary tree with $m$ leaves in which $t-1$ internal
nodes are AND gates and the others are OR gates, $1\le t\le m$. Every pair
$(y^0,y^1)$ in the support of a coupling for $\mathcal B$ built from the
couplings of Lemma~\ref{lem:binary} by Lemma~\ref{lem:subst} satisfies
$|y^0|=t-1$ and $|y^1|=t$.
\end{lemma}
\begin{proof}
On the support, every node value is one side of a pair of the coupling
of its gate. For an OR gate the children's values sum to its own value
($00\mapsto0$, a single one $\mapsto1$); for an AND gate they sum to one
plus its value. Summing over internal nodes, each non-root node is counted
once as a child, so $|y|$ plus the sum of the internal non-root values
equals the sum of all internal values plus $t-1$. Hence
$|y|=\mathcal B(y)+t-1$.
\end{proof}

\paragraph{Shifted gates.}
A monotone gate $g$ on $m$ inputs is \emph{shifted} if each input is
relevant and the inputs can be ordered so that moving a one to an empty
earlier position never decreases $g$: $g(y)\le g(y-e_j+e_i)$ whenever
$i<j$, $y_j=1$ and $y_i=0$. A weighted threshold gate
$[\sum_jw_jy_j\ge\theta]$ with positive weights that depends on all
inputs is shifted, with the inputs ordered by decreasing weight; so is
every nonconstant monotone symmetric gate. Since input $m$ is relevant,
there is $U\subseteq\{1,\ldots,m-1\}$ with $g(U)=0$ and
$g(U\cup\{m\})=1$, where we identify a set with its indicator vector.
Define the \emph{chain} $\mathcal B_U$ by $B_m=y_m$ and, for
$i=m-1,\ldots,1$,
\[
 B_i=y_i\wedge B_{i+1}\ \ (i\in U),\qquad B_i=y_i\vee B_{i+1}\ \ (i\notin U),
\]
with output $B_1$.

\begin{lemma}\label{lem:shifted}
Let $g$ be shifted, with $U$ and $\mathcal B_U$ as above. Every pair
$(y^0,y^1)$ in the support of a coupling for $\mathcal B_U$ built from the
couplings of Lemma~\ref{lem:binary} by Lemma~\ref{lem:subst} satisfies
$g(y^0)=0$ and $g(y^1)=1$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:layers}, at every OR node the values of the two
children sum to the value of the node, and at every AND node to one plus
it. Hence $y_i=[i\in U]+B_i-B_{i+1}$ for $i<m$, and summing,
\[
 \sum_{i\le k}y_i=|U\cap[k]|+B_1-B_{k+1}\quad(k<m),\qquad |y|=|U|+B_1 .
\]
Suppose $B_1=0$. Then every prefix of $y$ contains at most as many ones as
the same prefix of $U$, and both contain $|U|$ ones in total. If
$u_1<\cdots<u_s$ are the positions of the ones of $U$ and
$v_1<\cdots<v_s$ those of $y$, this says $u_l\le v_l$ for every $l$. Move
the ones of $y$ in the order $l=1,\ldots,s$ from $v_l$ to $u_l$. Each move
goes to an earlier position that is empty at that moment: the ones already
moved sit at $u_1,\ldots,u_{l-1}<u_l$, and the ones not yet moved sit at
$v_{l+1},\ldots>v_l\ge u_l$. The result is $U$, so $g(y)\le g(U)=0$. If
$B_1=1$, every prefix of $y$ with $k<m$ contains at least as many ones as
the same prefix of $U\cup\{m\}$, and both contain $|U|+1$ ones; the same
argument with the roles exchanged turns $U\cup\{m\}$ into $y$ by moving
ones to earlier positions, so $g(y)\ge g(U\cup\{m\})=1$.
\end{proof}

For example, the gate $[2y_1+y_2+y_3+y_4\ge3]$ has $U=\{1\}$ and chain
$y_1\wedge(y_2\vee y_3\vee y_4)$. Its top coefficient is zero, so shifted
gates need not have full degree.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We show by induction on the formula that every read-once threshold
formula $G$ with query costs $c_i$ has a coupling guaranteeing a pair
$(A,B)\in\cC$ with
\begin{equation}\label{eq:induct}
 \Phi(A,B)^p\ \ge\ \sum_{i}\Phi(c_i,c_i)^p=2^{p/2}\sum_i c_i^p .
\end{equation}
A variable has the coupling $(0,1)$ with $(A,B)=(c_i,c_i)\in\cC$. If the
root of $G$ is a NOT, exchange the two sides of the coupling of its child
and the two charges; $\cC$ and $\Phi$ are invariant.

Let the root be a nonconstant symmetric gate $g$ of fan-in $m$ with
children $G_1,\ldots,G_m$, which by induction have couplings
guaranteeing $(a_j,b_j)\in\cC$. Let $g_k$ be its value on inputs of
weight $k$; there is $1\le t\le m$ with $g_{t-1}\ne g_t$. Suppose first
$g_{t-1}=0$ and $g_t=1$. Choose a binary tree $\mathcal B$ with $m$
leaves and $t-1$ AND gates. Applying Lemmas~\ref{lem:binary}
and~\ref{lem:subst} from the leaves of $\mathcal B$ upward, with leaf $j$
charged $(a_j,b_j)$, gives a coupling $\nu$ for $\mathcal B$ guaranteeing
$(A,B)\in\cC$, and iterating \eqref{eq:binary} gives
$\Phi(A,B)^p\ge\sum_j\Phi(a_j,b_j)^p$. By Lemma~\ref{lem:layers} every
pair of $\nu$ has weights $t-1$ and $t$, so $\nu$ is also a coupling for
$g$; the guarantee \eqref{eq:guar} does not refer to the function. Now
Lemma~\ref{lem:subst} with outer function $g$ gives a coupling for $G$
guaranteeing $(A,B)$, and \eqref{eq:induct} follows from the induction
hypothesis. If $g_{t-1}=1$ and $g_t=0$, apply this to $\neg g$, which
has $(\neg g)_{t-1}=0$ and $(\neg g)_t=1$: the coupling $\nu$ with its two
sides exchanged is a coupling for $g$, and it guarantees $(B,A)\in\cC$,
which has the same potential.

If the root is a shifted gate, the same argument applies with the chain
$\mathcal B_U$ in place of $\mathcal B$, by Lemma~\ref{lem:shifted}.
A weighted threshold gate $[\sum_jw_jy_j\ge\theta]$ that depends on all
inputs equals $g'(y')$, where $y'_j=1-y_j$ for $w_j<0$ and $y'_j=y_j$
otherwise, and $g'$ is the threshold gate with weights $|w_j|$ and
threshold $\theta+\sum_{w_j<0}|w_j|$, which is shifted. For each child
with $w_j<0$ we exchange the two sides of its coupling and its two
charges, as for NOT; $\cC$ and $\Phi$ are invariant, so the case of $g'$
applies.

At the root, $\max\{A,B\}\ge\Phi(A,B)/\sqrt2\ge(\sum_ic_i^p)^{1/p}$, and
Lemma~\ref{lem:err} completes the proof. With unit costs the bound is
$(1-2\eps)n^{1/p}=(1-2\eps)n^\alpha$.
\end{proof}

\begin{remark}
The same proof gives $\Rb_{\eps,c}(F)\ge(1-2\eps)2^{-1/2}
(\sum_i\Phi(a_i,b_i)^p)^{1/p}$ when reading $x_i$ costs $a_i$ on a zero and
$b_i$ on a one, provided $(a_i,b_i)\in\cC$ for each $i$.
\end{remark}

\section{A two-variable power inequality}\label{sec:power}

The rest of the paper proves Lemma~\ref{lem:binary}. The first step
removes the exponent $p$: Lemma~\ref{lem:power} bounds the $p$-th power
sum of two numbers by a quadratic expression, so that the binary
inequality becomes a comparison of quadratic forms. Section~\ref{sec:prop}
then treats the choice $\rho=a/(a+c)$ and Section~\ref{sec:unequal} the
case in which the second input is much more expensive on its one side.

Write $L=\lambda/2=(1+\sqrt{33})/8$. Then $\lambda^2=2+L$, that is,
$4L^2=2+L$, and $2^{2/p}=\lambda^2$.

\begin{lemma}\label{lem:power}
For $u,v>0$ and $t=(u-v)/(u+v)$,
\begin{equation}\label{eq:power}
 (u^p+v^p)^{2/p}\ \le\ u^2+v^2+L\,uv\,(1-t^2/4).
\end{equation}
\end{lemma}
\begin{proof}
We use $0.843<L<27/32$ and $1.32<p<1.33$. The latter follows from
$(2\cdot0.843)^{133}>2^{100}$ and $(27/16)^{33}<2^{25}$, since
$p=1/\log_2(2L)$. By symmetry and homogeneity take
$u=1+\sqrt z$ and $v=1-\sqrt z$ with $0\le z<1$, so $t=\sqrt z$. Put
\[
 m(z)=\tfrac12\bigl((1+\sqrt z)^p+(1-\sqrt z)^p\bigr)
 =\sum_{k\ge0}\binom p{2k}z^k,\qquad k_0=2/p,\qquad N(z)=m(z)^{k_0}.
\]
For $1<p<2$ the coefficients $\binom p{2k}$ are positive, so $m$, $m'$,
$m''$, $m'''$ are nonnegative on $[0,1)$, $m\ge1$,
$m'\le m'(1)=p2^{p-3}<0.43$ and $m''\ge2\binom p4$. Hence
\[
 3mm''\ \ge\ \tfrac14p(p-1)(2-p)(3-p)\ >\ \tfrac12(0.43)^2\ >\ (2-k_0)(m')^2,
\]
using $k_0>1.5$. Differentiating,
\[
 N'''=k_0m^{k_0-3}\bigl(m^2m'''+(k_0-1)m'\bigl(3mm''-(2-k_0)(m')^2\bigr)\bigr)\ \ge0 .
\]
Let $P$ be the quadratic with $P(0)=N(0)$, $P'(0)=N'(0)$ and $P(1)=N(1)$.
The interpolation remainder is $N'''(\xi)z^2(z-1)/6\le0$, so $N\le P$ on
$[0,1)$. (One can interpolate at an endpoint $s<1$ instead of $1$ and let
$s\to1$.) The left side of \eqref{eq:power} is $(2m)^{2/p}=\lambda^2N(z)$.
The right side is the quadratic $R(z)=2+2z+L(1-z)(1-z/4)$. Both
$\lambda^2P$ and $R$ equal $2+L$ at $0$ and $4$ at $1$, and
$R'(0)=2-\frac54L>(2+L)(p-1)=\lambda^2N'(0)$. Two quadratics that agree
at $0$ and $1$ differ by a multiple of $z(1-z)$, so $R\ge\lambda^2P\ge
\lambda^2N$ on $[0,1]$.
\end{proof}

\section{Proportional hiding}\label{sec:prop}

Here the one of the OR is hidden in each input with probability
proportional to that input's cost on the zero side, so that both inputs
cost the same per unit of $h$ on the zero side. This is the case of
inputs of comparable cost, and it contains the game tree. Here $A$ and $B$
are given by the Saks--Wigderson recursion; what is new is the inequality
\eqref{eq:binary} for them.

In \eqref{eq:prop} normalize $a+c=1$ and put $x=a$, $y=c$,
$w=b/a-\frac12$, $v=d/c-\frac12$, so $w,v\in[0,\frac32]$. Then
\[
 A=1,\qquad B=\tfrac12+x^2w+y^2v\in[\tfrac12,2],
\]
so $(A,B)\in\cC$. Let
\[
 q(w)=Q(1,\tfrac12+w)=\tfrac34+3w-w^2,\quad R=\sqrt{q(w)},\quad
 S=\sqrt{q(v)},
\]
\[
 C=\tfrac{w+v}2,\quad D=\tfrac{w-v}2,\quad z=x-y,\quad
 t=\frac{xR-yS}{xR+yS},\quad C_*=\frac{3L}{2(1+L)} .
\]
The two child potentials are $xR$ and $yS$. By Lemma~\ref{lem:power} it
suffices that the following quantity be nonnegative; the identity is a
direct computation:
\begin{multline}\label{eq:ident}
 \frac{Q(1,B)-x^2R^2-y^2S^2}{xy}-L\,RS\,(1-t^2/4)\\
 =(1+L)(C-C_*)^2+(zC+2D)^2+\tfrac L2(R-S)^2-(2-L)D^2+\tfrac L4RSt^2 .
\end{multline}
Indeed the fraction on the left equals $\frac32+xw^2+yv^2+(xw-yv)^2$;
replace $RS$ by $(R^2+S^2-(R-S)^2)/2$ and complete the square using
$4L^2=2+L$.

If $zD\ge0$ then $(zC+2D)^2\ge4D^2$ and the right side is nonnegative.
Otherwise $D\ne0$, so $w\ne v$ and $0<C<\frac32$; in particular $3-2C>0$.
Put
\[
 H=\frac{2(3-2C)}{(R+S)^2},\qquad P=\frac{L\,RS}4 .
\]
Since $q(w)-q(v)=(w-v)(3-w-v)$, we have $(R-S)/(R+S)=DH$, hence
$t=(z+DH)/(1+zDH)$ and, as $-1<zDH<0$, $t^2\ge(z+DH)^2$. Minimizing a
quadratic in $z$,
\[
 (zC+2D)^2+P(z+DH)^2\ \ge\ \frac P{P+C^2}\,(2-CH)^2D^2 .
\]
Also $(R-S)^2=4D^2(3-2C)^2/(R+S)^2$ and $(R+S)^2\le2(q(w)+q(v))\le4q(C)$
by concavity of $q$. Dividing by $D^2$, it suffices to check
\begin{equation}\label{eq:nine}
 \frac{(1+L)(C-C_*)^2}{D^2}+\frac{L(3-2C)^2}{2q(C)}
 +\frac P{P+C^2}(2-CH)^2\ \ge\ 2-L .
\end{equation}

\paragraph{Nine rational bounds.}
Note $0.686<C_*<0.687$ and $2-L<1.157$. On an interval $[a_0,b_0]$ for
$C$ put
\[
 \begin{gathered}
 d_0=\min\{b_0,\tfrac32-a_0\},\qquad e_0=\dist([a_0,b_0],[0.686,0.687]),\\
 m\le\sqrt{q(\max\{0,2a_0-\tfrac32\})},\qquad n\le\sqrt{q(\min\{\tfrac32,2a_0\})}.
 \end{gathered}
\]
At fixed $C$, both $R+S$ and $RS$ are minimized when $|D|$ is largest,
because $\sqrt q$ and $\log q$ are concave; then one of $w,v$ is $0$ or
$\frac32$, and since $q$ is increasing on $[0,\frac32]$ we get $R+S\ge m+n$
and $RS\ge mn$. Also $|D|\le d_0$, and $CH\le\frac{2C(3-2C)}{(m+n)^2}\le
\frac9{4(m+n)^2}<2$ in each row below. With $\ell=0.843<L$ and
$P_0=\ell mn/4$, the left side of \eqref{eq:nine} is at least
\begin{equation}\label{eq:ten}
 \frac{(1+\ell)e_0^2}{d_0^2}+\frac{\ell(3-2b_0)^2}{2q(b_0)}
 +\frac{P_0}{P_0+b_0^2}\Bigl(2-\frac9{4(m+n)^2}\Bigr)^2 .
\end{equation}
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$a_0$ & $b_0$ & $m$ & $n$ & lower bound on \eqref{eq:ten}\\
\midrule
0 & .50 & .86 & .86 & 1.68\\
.50 & .65 & .86 & 1.65 & 1.65\\
.65 & .75 & .86 & 1.72 & 1.37\\
.75 & .80 & .86 & 1.73 & 1.25\\
.80 & .85 & 1.01 & 1.73 & 1.30\\
.85 & .90 & 1.14 & 1.73 & 1.35\\
.90 & 1.00 & 1.24 & 1.73 & 1.33\\
1.00 & 1.10 & 1.41 & 1.73 & 1.75\\
1.10 & 1.50 & 1.53 & 1.73 & 2.59\\
\bottomrule
\end{tabular}
\end{center}
The entries of $m,n$ are checked by squaring, and each final entry is a
rational lower bound obtained by substitution. Each exceeds $1.157>2-L$,
which proves \eqref{eq:nine} and the proportional case.

\section{Unequal hiding}\label{sec:unequal}

Here the second input is much more expensive than the first on its one
side. This is the case in which the Saks--Wigderson recursion does not grow
with the cost of the second input (Section~\ref{sec:binary}), and it is the
one place where our coupling differs from theirs: the one is placed in the
first input with probability $x/(1+x)$, which is smaller than the
proportional choice $a/(a+1)$ because $x<a$. The hiding probability is chosen so that an algorithm pays the same,
per unit of $h$ on the one side, whether it reads only the first input or
reads both; equation~\eqref{eq:x} expresses this balance.

In the case $d-b>c$ set $c=1$, take $x$ from \eqref{eq:x}, and put
$s=a/x$ and $r=b/a$. From $a/x=x+d-b-a$ we get
\[
 a=xs,\quad b=xsr,\quad d=s+x((r+1)s-1),\qquad
 A=1+x,\quad B=s+xsr .
\]
Here $s>1$ because $x<a$; $d>1$ because $d-b>1$; $d\le2$ because
$(1,d)\in\cC$; $\frac12\le r\le2$; and $s=(x+d)/(1+x+xr)\le d$ because
$d(1+r)\ge1$. So $1<s\le d\le2$. Moreover $B=s(1+xr)\ge1+x/2=A/2+\frac12$
and $B=d+x-a<d\le2\le2A$, so $(A,B)\in\cC$. Write
$W(r)=\sqrt{4r-1-r^2}$, so the child potentials are $U=xsW(r)$ and
$V=W(d)$. Direct expansion gives
\[
 \frac{Q(A,B)-U^2-V^2}{UV}
 =\frac{2(1+s^2-s)+x\bigl((rs-s+1)^2+s^2-1\bigr)}{s\,W(r)W(d)}
 \ \ge\ \frac{2+xr^2}{3-(2-r)^2/2}.
\]
Indeed $1+s^2-s\ge s$ and $(rs-s+1)^2+s^2-1=sr^2+s(s-1)(r^2-2r+2)\ge sr^2$,
while $2W(r)W(d)\le W(r)^2+W(d)^2\le(3-(2-r)^2)+3$.

Since $W\le\sqrt3$, $s\le2$ and $W(d)\ge\sqrt2$ for $d\in[1,2]$, we have
$U/V\le\sqrt6\,x\le5x/2$. Put $z=5x/2$, $z'=\min\{z,1\}$ and
\[
 J=\frac{27}{32}\Bigl(1-\frac14\Bigl(\frac{1-z'}{1+z'}\Bigr)^2\Bigr).
\]
If $z\le1$ then $U/V\le z$ gives $|t|\ge(1-z)/(1+z)$ for
$t=(U-V)/(U+V)$; in all cases $J\ge L(1-t^2/4)$ because $L<27/32$. By
Lemma~\ref{lem:power} it suffices that $2+xr^2\ge J(3-(2-r)^2/2)$. The
minimum of $xr^2+J(2-r)^2/2$ over real $r$ is $4xJ/(2x+J)$, so it suffices
that
\begin{equation}\label{eq:eleven}
 (2-J)x+J-\tfrac32J^2\ \ge\ 0 .
\end{equation}
If $z\ge1$ then $x\ge2/5$ and $J=27/32$, and \eqref{eq:eleven} holds. For
$0\le z\le1$ multiply the left side by $10\cdot128^2(1+z)^4$ and
substitute $x=2z/5$; the result is
\[
 5265-13540z-88666z^2+323868z^3+308369z^4+89600z^5 .
\]
Discard the last two terms, which are nonnegative, and use
$z^3\ge z^2/2-z/16$, which is $z(z-\frac14)^2\ge0$. The remaining quadratic
$5265-33781.75z+73268z^2$ has positive leading coefficient and negative
discriminant. This proves \eqref{eq:eleven}, completing the proof of
Lemma~\ref{lem:binary} and hence of Theorem~\ref{thm:main}.

\section{Monotone gates of small fan-in}\label{sec:small}

Call an input of a binary AND--OR tree \emph{reluctant} if at every OR
gate at most one child is one and at every AND gate at least one child is
one. The couplings of Section~\ref{sec:proof} are supported on reluctant
inputs, and every reluctant input of either output value has positive
probability under the corresponding marginal, by induction, since every
hiding probability lies strictly between $0$ and $1$. So a gate $g$ that
agrees with some binary AND--OR tree on all of that tree's reluctant
inputs inherits the conclusion of Lemma~\ref{lem:binary} iterated over the
tree.

\begin{proof}[Proof of Corollary~\ref{cor:small}]
Fix $S$ with a nonzero coefficient. Remove constant gates and simplify.
A nonconstant monotone function vanishes at the all-zero input, so in a
composition of nonconstant monotone gates on disjoint blocks every child
polynomial has zero constant term. A nonzero monomial of the composition
therefore selects a nonzero monomial of the parent gate, on a set of
children, and a nonzero monomial of each selected child. Set the leaves
outside $S$ to zero. The unselected children become zero, and after
simplification every remaining gate has full degree on its remaining
children, since the top coefficient of a disjoint composition is the
product of the top coefficients. A weighted threshold gate with positive
weights and some inputs fixed to zero is again one, or constant, and a
gate of full degree depends on all of its inputs, so the remaining
weighted threshold gates are shifted. It therefore suffices that every
monotone gate of full degree on at most four bits agrees with a binary
AND--OR tree on that tree's reluctant inputs; then
Theorem~\ref{thm:main}'s induction, with Lemma~\ref{lem:shifted} for the
threshold gates, applies to the restricted formula, and restriction does
not increase $\Rb_{\eps,c}$. For the last statement no restriction is
needed: a monotone gate with at most three inputs that depends on all of
them has full degree, and on four inputs the only such gates without full
degree are the two families named below, of which the threshold family
is shifted.

It remains to check the gates. On one input the only monotone gate of
full degree is the identity. On two inputs the full-degree monotone gates
are AND and OR. On three inputs they are AND, OR, majority, and the
relabelings of $x_1\wedge(x_2\vee x_3)$ and $x_1\vee(x_2\wedge x_3)$; all are
binary AND--OR trees or threshold gates. On four inputs there are $114$
monotone functions that depend on all variables; $16$ of them have top
coefficient zero, namely the $12$ relabelings of the path gate
$x_1x_4\vee x_3x_4\vee x_2x_3$ and the $4$ relabelings of
$x_4(x_1\vee x_2\vee x_3)\vee x_1x_2x_3=[x_1+x_2+x_3+2x_4\ge3]$. The
second family is shifted and is covered by Lemma~\ref{lem:shifted}; the
first is the path gate of the introduction, for which the bound in terms
of leaves fails. The remaining $98$ fall
into $18$ orbits under permutations of the inputs, and the table below
gives one representative of each with a binary AND--OR tree that agrees
with it on all of that tree's reluctant inputs. Here juxtaposition is AND,
and an AND or OR of three inputs stands for either binary tree, which
have the same reluctant inputs. Each row is checked by listing the
reluctant inputs of the tree: on these an OR has at most one true input
and an AND at least one, so the zero side and the one side of a tree with
$k$ AND gates have weight $k$ and $k+1$.
\begin{center}\small
\begin{tabular}{rll}
\toprule
Orbit & Representative & Agreeing tree\\
\midrule
1 & $x_1x_2x_3x_4$ & $x_1x_2x_3x_4$\\
6 & $x_1x_3x_4\vee x_2x_3x_4$ & $(x_1\vee x_2)x_3x_4$\\
4 & $x_1x_2x_4\vee x_1x_3x_4\vee x_2x_3x_4$ & $(x_1\vee x_3)x_2x_4$\\
12 & $x_3x_4\vee x_1x_2x_4$ & $(x_1x_2\vee x_3)x_4$\\
4 & $x_1x_4\vee x_2x_4\vee x_3x_4$ & $(x_1\vee x_2\vee x_3)x_4$\\
1 & $\Thr^4_3$ & $(x_1\vee x_4)x_2x_3$\\
6 & $x_3x_4\vee x_1x_2x_3\vee x_1x_2x_4$ & $x_1x_2(x_3\vee x_4)$\\
12 & $x_2x_4\vee x_3x_4\vee x_1x_2x_3$ & $x_1x_2x_3\vee x_4$\\
4 & $x_4\vee x_1x_2x_3$ & $x_1x_2x_3\vee x_4$\\
3 & $x_1x_4\vee x_2x_3$ & $x_1x_4\vee x_2x_3$\\
12 & $x_1x_4\vee x_2x_3\vee x_2x_4\vee x_3x_4$ & $(x_1\vee x_2\vee x_3)x_4$\\
3 & $(x_1\vee x_2)(x_3\vee x_4)$ & $(x_1\vee x_2)(x_3\vee x_4)$\\
6 & $x_1x_3\vee x_2x_3\vee x_1x_4\vee x_2x_4\vee x_3x_4$ & $x_1\vee x_2\vee x_3x_4$\\
12 & $x_4\vee x_1x_3\vee x_2x_3$ & $(x_1\vee x_2)x_3\vee x_4$\\
1 & $\Thr^4_2$ & $(x_1\vee x_3\vee x_4)x_2$\\
4 & $x_4\vee x_1x_2\vee x_1x_3\vee x_2x_3$ & $x_1x_3\vee x_2\vee x_4$\\
6 & $x_3\vee x_4\vee x_1x_2$ & $x_1x_2\vee x_3\vee x_4$\\
1 & $x_1\vee x_2\vee x_3\vee x_4$ & $x_1\vee x_2\vee x_3\vee x_4$\\
\bottomrule
\end{tabular}
\end{center}
The orbit sizes add up to $98$. The script repeats the whole check by
machine: it generates all monotone truth tables, computes the pairs
$(L_0,L_1)$ of reluctant zero- and one-inputs of all binary AND--OR trees
on each set of labels (a leaf has $(\{0\},\{1\})$, and children with pairs
$(L_0,L_1)$ and $(R_0,R_1)$ give $M=(L_0\times R_1)\cup(L_1\times R_0)$ and
the parent pairs $(L_0\times R_0,M)$ for OR and $(M,L_1\times R_1)$ for
AND), and finds the following counts.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Fan-in & 1 & 2 & 3 & 4 & 5\\
\midrule
Pairs $(L_0,L_1)$ of binary trees & 1 & 2 & 8 & 52 & 472\\
Full-degree monotone gates & 1 & 2 & 9 & 98 & 5724\\
Gates with no matching pair & 0 & 0 & 0 & 0 & 534\\
\bottomrule
\end{tabular}
\end{center}
\end{proof}

\paragraph{An obstruction on five bits.}
Let $C_5$ accept when the set of ones contains an edge of the five-cycle.
It is monotone and transitive, and its losing sets number $1,5,5$ in sizes
$0,1,2$, so its alternating sum is nonzero and it has full degree. It has
no matching binary tree. On a reluctant input the weight equals the number
of AND gates plus the output, and a winning input of $C_5$ has at least two
ones while a losing one has at most two, so a matching tree has one or two
AND gates. With one AND gate, let $A$ and $B$ be the leaf sets of its two
children and $D$ the remaining leaves. Every pair in $A\times B$ and every
pair in $(A\cup B)\times D$ is a reluctant winner, hence an edge of $C_5$;
for $D\ne\emptyset$ this forces a triangle, and otherwise a spanning
complete bipartite subgraph, both impossible in $C_5$. With two
incomparable AND gates, a reluctant loser can take a leaf from either
child of each AND, which forces a $4$-cycle in the complement of $C_5$.
With nested AND gates, take leaves $i,j$ in opposite children of the inner
AND and $k$ in the other child of the outer AND; each pair among $i,j,k$
is a reluctant loser, which forces a triangle in the complement, itself a
five-cycle. So the binary reduction fails, although $C_5$ has full
degree; the script confirms that no pair matches.

\section{Gates with one dominant input}\label{sec:dominant}

Our method gives the following sufficient condition for the exponent
$\alpha$ on all monotone functions of full degree: for every monotone gate
$g$ of full degree and all input charges $(a_i,b_i)\in\cC$, find a
coupling for $g$ guaranteeing some $(A,B)\in\cC$ with
$\Phi(A,B)^p\ge\sum_i\Phi(a_i,b_i)^p$. By restriction to a top monomial,
as in the proof of Corollary~\ref{cor:small}, this would give
$R(f)=\Omega(\deg(f)^\alpha)$ for every monotone $f$, a function with one
gate.

We prove the condition, for any fan-in, when one input dominates the
others. Let $d_j=\Phi(a_j,b_j)$.

\begin{proposition}\label{prop:dominant}
Let $g$ be a monotone gate of full degree with $m\ge2$ inputs and charges
$(a_j,b_j)\in\cC$. Let $D=d_i=\max_jd_j$ and $L=(\sum_{j\ne i}d_j^2)^{1/2}$.
There is a coupling for $g$ that guarantees a pair $(A,B)\in\cC$ with
\[
 \Phi(A,B)\ \ge\ D+\tfrac1{40}\min\{4D,L\}.
\]
Hence the condition holds for $g$ whenever
$\sum_{j\ne i}d_j^p\le\frac p{40}D^{p-1}\min\{4D,L\}$.
\end{proposition}

The proof uses three facts. First, for $(a,b)\in\cC$ we have
$\Phi(a,b)\le\sqrt3\min\{a,b\}$, since for $a\le b$,
$3a^2-Q(a,b)=(b-2a)^2$.

\begin{lemma}\label{lem:light}
Let the first input of a binary OR have charges $(a,b)\in\cC$ and the
second a coupling guaranteeing $(t,t)$ with $0<t\le\min\{a,b\}$. The coupling whose one
side has its single one on the second input with probability
$t/(2a+t)$ guarantees $(A,B)\in\cC$ with
$\Phi(A,B)\ge\Phi(a,b)+\sqrt3\,t/10$. The same holds for AND.
\end{lemma}
\begin{proof}
Here $\rho=2a/(2a+t)$ in Section~\ref{sec:binary}, so $A=\min\{a+t/2,\,2a+t\}=a+t/2$,
and the three terms of \eqref{eq:B} are $b+t/2$, $2a+t$ and
$b+t(a+t-b)/(2a+t)$. Write $v=b/a\in[\frac12,2]$. Each term is at least
$B=b+(1-v)t/2$: the first since $1-v\le1$, the second since $2a\ge b$, and
the third since $2a(a+t-b)-(a-b)(2a+t)=t(a+b)>0$. The pair $(A,B)$ is
guaranteed, and $B/A$ is affine in $v$; it equals $\frac12$ at
$v=\frac12$ and $2-\frac{3t}{2a+t}\le2$ at $v=2$, so $(A,B)\in\cC$. Expanding,
\[
 Q(A,B)-Q(a,b)=at(v^2-v+1)+\tfrac{t^2}4(2-2v-v^2)\ \ge\ \tfrac34at,
\]
since after dividing by $at$ the left side is affine in $s=t/a\in(0,1]$,
equal to $v^2-v+1\ge\frac34$ at $s=0$ and to $\frac34((v-1)^2+1)$ at $s=1$. Both
potentials are at most $\sqrt3$ times the first coordinate, so
$\Phi(A,B)+\Phi(a,b)\le\sqrt3(2a+t/2)\le\frac52\sqrt3\,a$, and
$\Phi(A,B)-\Phi(a,b)\ge\frac34at/(\frac52\sqrt3a)=\sqrt3t/10$. For AND,
swap all charges.
\end{proof}

\begin{lemma}\label{lem:orj}
Let $J$ be a set of inputs with charges in $\cC$ and $S=\sum_{j\in J}d_j$.
The coupling for $\bigvee_{j\in J}y_j$ whose zero side is all zeros and
whose one side has a single one, at $j$ with probability $d_j/S$,
guarantees $(t,t)$ with $t=S/(2\sqrt3)$, also when the tree may read
further inputs with fixed values.
\end{lemma}
\begin{proof}
On the zero side a stopping tree reads a fixed sequence $j_1,j_2,\ldots$
of inputs of $J$; let $W$ be the sum of $d_j$ over the inputs read. Then
$h=W/S$, and the cost on the zero side is at least $W/\sqrt3\ge th$. On
the one side the run agrees with the zero run until it reads the one, so
its expected cost is at least
\[
 \frac1{\sqrt3}\Bigl(\bigl(1-\tfrac WS\bigr)W+\sum_k\frac{d_{j_k}}S\sum_{l\le k}d_{j_l}\Bigr)
 \ \ge\ \frac1{\sqrt3}\Bigl(W-\frac{W^2}{2S}\Bigr)\ \ge\ \frac{W}{2\sqrt3}=th.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:dominant}]
Put the dominant input first and write $u(y)=g(1,y)-g(0,y)$ for
$y\in\{0,1\}^{m-1}$. Since $g$ is monotone, $u$ is Boolean, and its top
coefficient is that of $g$, so $\sum_y(-1)^{|y|+u(y)}\ne0$. Let $E$ be the
larger of the sets on which $(-1)^{|y|+u(y)}$ is $+1$ or $-1$, so
$|E|>2^{m-2}$. Following Huang's proof of the sensitivity conjecture \cite{huang},
define matrices indexed by the cube by $M_0=(0)$ and
$M_k=\bigl(\begin{smallmatrix}M_{k-1}&d_kI\\ d_kI&-M_{k-1}\end{smallmatrix}\bigr)$,
over the inputs $k\ne i$. Then $M^2=L^2I$ and $M$ has trace zero, so the
eigenvalue $L$ has a $2^{m-2}$-dimensional eigenspace, which meets the
vectors supported on $E$. At a largest entry $v_y$ of such an eigenvector,
$L|v_y|\le\sum|M_{yy'}||v_{y'}|$ over neighbours $y'\in E$, so the
neighbours of $y$ in $E$ along directions $k$ have total weight
$\sum d_k\ge L$. Along each such edge $|y|$ changes parity while
$(-1)^{|y|+u(y)}$ does not, so $u$ changes. At least half of this weight,
$S\ge L/2$, lies on directions $J$ in which $y$ has the same bit; by
duality ($g\mapsto\neg g(\neg y)$, which swaps all charges) we may assume
these bits are zero.

Fix the inputs outside $\{i\}\cup J$ to the values of $y$, using for each
such child any fixed input of the right value. If $u(y)=1$, then
$g(0,y)=0$, $g(1,y)=1$, and for $j\in J$ monotonicity and $u(y+e_j)=0$
give $g(0,y+e_j)=g(1,y+e_j)=1$; so on these words $g$ agrees with
$x_i\vee\bigvee_{J}y_j$. If $u(y)=0$, then $g(\cdot,y)=0$ and
$g(0,y+e_j)=0$, $g(1,y+e_j)=1$, so $g$ agrees with
$x_i\wedge\bigvee_{J}y_j$. In both cases combine the dominant input with
the coupling of Lemma~\ref{lem:orj} by Lemma~\ref{lem:light}, through
Lemma~\ref{lem:subst}, with $t=\min\{D/\sqrt3,\,S/(2\sqrt3)\}\le\min\{a_i,b_i\}$;
fixed inputs only add cost. This gives
$\Phi(A,B)\ge D+\sqrt3t/10\ge D+\frac1{40}\min\{4D,L\}$. Finally, by
convexity $\Phi(A,B)^p\ge D^p+pD^{p-1}(\Phi(A,B)-D)$.
\end{proof}

\section{Open problems}\label{sec:open}

\paragraph{Monotone gates.}
The condition of Section~\ref{sec:dominant} holds for shifted gates
(Lemma~\ref{lem:shifted}), which include all weighted threshold gates, for
all monotone gates of full degree on at most four bits
(Section~\ref{sec:small}), and for gates with one dominant input
(Proposition~\ref{prop:dominant}). On five bits the reduction to binary
trees fails for the five-cycle gate $C_5$. A companion note \cite{gates}
checks by computer, in exact arithmetic, that the condition holds for
every monotone gate of full degree on five bits when all incoming pairs
are equal, and that for arbitrary charges on at most five bits it holds
with $p$ replaced by $1000/667$. Does the condition hold for $C_5$ with
arbitrary charges, and for every monotone gate of full degree? A positive
answer would give $R(f)=\Omega(\deg(f)^\alpha)$ for every monotone $f$;
the companion paper \cite{dh} proves the exponent $2/3$ by a different
method.

\paragraph{Gates of bounded fan-in.}
For general functions the conjecture is false \cite{abblss,ms}, and the
counterexamples also refute it for read-once formulas over gates of
bounded fan-in. Take one pointer function $f$ from \cite{abblss} on
enough variables that $R_0(f)<D(f)^{\alpha}$, and compose it with itself
$h$ times. Deterministic complexity multiplies under composition
\cite{montanaro}, and zero-error complexity is at most multiplicative,
since an outer zero-error algorithm can answer each query by an inner
one; so $R_0(f^{\circ h})\le R_0(f)^h<D(f^{\circ h})^{\alpha}$ by a factor
that grows with $h$. The conjecture therefore needs a restriction on the
gates. It remains open for read-once formulas over monotone gates of
bounded fan-in.

\appendix
\section{Verification}\label{sec:checks}
A Python script, \texttt{check-read-once-sharp.py}, accompanies the paper
as an ancillary file; it uses only the standard library. The proofs do
not depend on it: every step it checks exactly can also be checked by
hand. It recomputes the constants in the proof of Lemma~\ref{lem:power},
the nine rows of the table in Section~\ref{sec:prop} and the polynomial
of Section~\ref{sec:unequal} with exact rational arithmetic, verifies
every row of the orbit table in Section~\ref{sec:small} and that the
orbits cover all $98$ gates, recomputes the counts table there, and
confirms that $C_5$ has no matching pair. For Lemma~\ref{lem:shifted} it
lists every shifted gate with at most five inputs, $117$ of them ($9$
without full degree), and checks every chain against the gate; it does the
same for random weighted threshold gates with six to eight inputs. It
verifies that the path algorithm described before Corollary~\ref{cor:small}
never errs and costs exactly $\frac{11}4$ on its worst input, that
$D(P)=3$, and that the other four-input gates without full degree are
shifted. It checks the identity in Lemma~\ref{lem:light} exactly, and it
tests Lemmas~\ref{lem:light} and~\ref{lem:orj} and the coupling of
Proposition~\ref{prop:dominant} against every stopping tree on random
charges and on random full-degree gates with up to four inputs. It also tests identity~\eqref{eq:ident}, Lemma~\ref{lem:power} on a grid, and the
inequality \eqref{eq:binary} together with $(A,B)\in\cC$ on random charges
whose two children differ in scale by up to $10^4$; the smallest relative
margin occurs at the equality point $b/a=d/c=2/\lambda$. It recomputes the table of Section~\ref{sec:intro} on the family of
Heiman and Wigderson, and checks exactly on random rational charges that
the choice $\rho=a/(a+c)$ reproduces the Saks--Wigderson recursion. It also checks
the coupling formulas of Section~\ref{sec:binary} against a direct
evaluation and confirms the example above in which another $\rho$ gives a
larger potential. Finally, for random read-once AND--OR formulas with up to seven
leaves and random costs, it builds the composed coupling of
Lemmas~\ref{lem:subst} and~\ref{lem:binary} explicitly and verifies
\eqref{eq:guar} against every stopping tree by dynamic programming over
partial assignments. On these small formulas, increasing the charges by
two percent produced a violation in every formula with at least three
leaves. We do not claim that the recursive charges are the best that the
composed coupling guarantees on larger formulas, and we have not
verified that the choice of $\rho$ maximizes the potential; the proof
needs neither. In our runs, with more samples than
the script's defaults, $300{,}000$ random charge pairs and $1{,}200$
formulas with up to eight leaves showed no failure, and a local search for
the minimum of the margin in~\eqref{eq:binary} converged to the equality
point. None of these numerical tests is used in the proofs.

\end{document}